\documentclass[11pt]{article}

\usepackage[letterpaper,left=1.12in,right=1.12in,top=1.00in,bottom=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage{cite}
\usepackage{authblk}

\hypersetup{
	colorlinks=true,
	linkcolor=blue,
	filecolor=blue,
	urlcolor=blue,
	citecolor=cyan,
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem*{problem}{Problem}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\case}[1]{\par\smallskip\noindent\textbf{Case #1.}\enspace}

\allowdisplaybreaks
\numberwithin{equation}{section}
\begin{document}

\title{A sharp inequality for judicious partitions}

\author[1]{Qi Wu\footnote{Email: wuqimath@163.com.}}

\author[2]{Jiabao Yang\footnote{Email: jbyang1215@163.com. }}

\date{}

\affil[1]{\small School of Mathematics and Statistics, Jiangsu Normal University, Xuzhou, Jiangsu 221116, China}
\affil[2]{\small School of Mathematics, Nanjing University, Nanjing, Jiangsu, 210093, China }

\maketitle

\begin{abstract}
Let $G$ be a graph with $m$ edges.
For $X\subseteq V(G)$, let $e(X)$ denote the number of edges with both ends in $X$.
In this paper, we prove that for every integer $k\ge2$, there is a partition $V_1,\ldots,V_k$ of $V(G)$ such that
\[
 \binom{k+1}{2}e(V_i)+\frac{k}{2}\sum_{j\ne i}e(V_j)\le m
 \quad \text{for every } 1\le i\le k.
\]
The coefficient $k/2$ is best possible, which answers a question of Bollob\'as and Scott.
Moreover, if $m>0$, then $m$ can be replaced by $m-1$ unless the nonisolated vertices of $G$ induce $K_{kd+1}$ for some positive integer $d$.
For the same partition, we obtain sharp bounds on the number of edges in each class and on the size of the $k$-cut.
We also characterize the extremal graphs and describe a deterministic algorithm for finding such a partition in polynomial time.
\end{abstract}

\section{Introduction}

All graphs considered in this paper are finite and simple.
Let $G$ be a graph with $m$ edges.
For $X\subseteq V(G)$, we denote by $G[X]$ the subgraph of $G$ induced by $X$ and by $e(X)$ the number of edges of $G[X]$.
Given a partition $V_1,\ldots,V_k$ of $V(G)$, the edges joining distinct classes form a \emph{$k$-cut} of $G$.
We denote its size by
\[
 e(V_1,\ldots,V_k)=m-\sum_{i=1}^k e(V_i).
\]
We allow empty classes.
If $|V(G)|\ge k$, we may fill the empty classes one at a time by moving a vertex from a class of size at least two, without increasing any $e(V_i)$.

The Max $k$-Cut problem is to find a $k$-partition of $V(G)$ minimizing $\sum_{i=1}^k e(V_i)$.
A related problem is to minimize $\max_{1\le i\le k}e(V_i)$.
To see the difference, suppose that each vertex is assigned independently and uniformly at random to one of the $k$ classes.
Since the expected value of $e(V_i)$ is $m/k^2$ for each $i$, there is a partition with $\sum_{i=1}^k e(V_i)\le m/k$.
However, this argument does not show that $e(V_i)\le m/k^2$ for all $1\le i\le k$ simultaneously.
Bollob\'as and Scott~\cite{BS02} called problems of this type \emph{judicious partitioning problems}.
For further results on Max $k$-Cut and judicious $k$-partitions, we refer the reader to~\cite{BS10} and the surveys~\cite{Scott,WH}.

In 1993, Bollob\'as and Scott~\cite{BS93} proved that every graph with $m$ edges has a $k$-partition satisfying
\[
 \binom{k+1}{2}e(V_i)\le m \quad \text{for every } 1\le i\le k.
\]
Since some class of every $k$-partition of $K_{k+1}$ contains an edge, the coefficient of $e(V_i)$ is best possible.
On the other hand, we may partition $V(K_{k+1})$ so that only one class contains an edge.
It is therefore natural to ask whether a positive multiple of $\sum_{j\ne i}e(V_j)$ can be added to the left hand side.

For $k=2$, Bollob\'as and Scott~\cite{BS02} observed that this coefficient can be taken to be one.
Indeed, we choose a bipartition $V_1,V_2$ of $V(G)$ such that $e(V_1,V_2)$ is maximum.
Each vertex has at least as many neighbors in the other class as in its own, since otherwise moving it to the other class would increase the size of the cut.
Summing over all vertices in $V_i$, we obtain $2e(V_i)\le e(V_1,V_2)$ for $i=1,2$.
It follows that
\[
 3e(V_1)+e(V_2)\le m
 \quad\text{and}\quad
 e(V_1)+3e(V_2)\le m.
\]

For $k\ge3$, Bollob\'as and Scott proposed the following problem.

\begin{problem}[Bollob\'as and Scott~\cite{BS02}]
Let $k\ge3$ be an integer.
Determine the largest constant $c(k)$ such that every graph $G$ with $m$ edges has a partition $V_1,\ldots,V_k$ of $V(G)$ satisfying
\begin{equation}\label{eq:problem}
 \binom{k+1}{2}e(V_i)+c(k)\sum_{j\ne i}e(V_j)\le m
 \quad\text{for every }1\le i\le k.
\end{equation}
In particular, is $c(k)=k/2$?
\end{problem}

By considering complete graphs, Bollob\'as and Scott~\cite{BS02} showed that $c(k)\le k/2$.
For fixed $k$ and $\varepsilon>0$, Xu and Yu~\cite{XY09} proved that every graph with sufficiently many edges has a partition satisfying~\eqref{eq:problem} with $k/(2+\varepsilon)$ in place of $c(k)$.
Later, Xu and Yu~\cite{XY11} proved that the coefficient $k/2$ suffices for all graphs if the right hand side of~\eqref{eq:problem} is increased to $m+17k^2/16$.
Kuang and Wang~\cite{KW} proved that $c(3)=3/2$.

In this paper, we answer the question of Bollob\'as and Scott in the affirmative for every $k\ge3$ and characterize the extremal graphs.

\begin{theorem}\label{thm:main}
Let $k\ge2$ be an integer and let $G$ be a graph with $m$ edges.
Then $V(G)$ has a partition $V_1,\ldots,V_k$ such that
\begin{equation}\label{eq:main}
 \binom{k+1}{2}e(V_i)+\frac k2\sum_{j\ne i}e(V_j)\le m
 \quad\text{for every }1\le i\le k.
\end{equation}
In particular, $c(k)=k/2$ for $k\ge3$.

Suppose further that $m>0$.
In the following two assertions, we disregard isolated vertices.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,
                  topsep=4pt,itemsep=3pt,parsep=0pt]
\item We may replace $m$ in~\eqref{eq:main} by $m-1$ unless $G=K_{kd+1}$ for some positive integer $d$.
For $K_{kd+1}$, the bound $m$ is best possible.

\item For $k\ge3$ and $m>1$, the bound $m-1$ is best possible if and only if $G$ is obtained from one of the complete graphs in \textup{(i)} by adding either a pendant edge or a disjoint edge.
\end{enumerate}
\end{theorem}

Equivalently, $G$ is extremal in Theorem~\ref{thm:main}(ii) if and only if the deletion of some edge leaves $K_{kd+1}$ and possibly some isolated vertices, where $d$ is a positive integer.

To see why $K_{kd+1}$ is extremal, note that the largest left hand side in~\eqref{eq:main} is
\begin{equation}\label{eq:largest}
 \frac{k}{2}\left(\sum_{i=1}^k e(V_i)+k\max_{1\le i\le k}e(V_i)\right).
\end{equation}
In any $k$-partition of $K_{kd+1}$, some class has at least $d+1$ vertices.
Moreover, if two classes have sizes $a$ and $b$ with $a\ge b+2$, then moving a vertex from the larger class to the smaller one decreases $\sum_{i=1}^k e(V_i)$ by $a-b-1$.
Thus a partition with class sizes $d+1,d,\ldots,d$ minimizes both terms in~\eqref{eq:largest}, and the minimum value of~\eqref{eq:largest} is
\begin{equation}\label{eq:clique}
 \frac k2\left(k\binom d2+d+k\binom{d+1}{2}\right)=\binom{kd+1}{2}.
\end{equation}
It follows that every partition of $K_{kd+1}$ satisfying~\eqref{eq:main} has class sizes $d+1,d,\ldots,d$, up to a permutation of the classes.
In particular, for $d=2$, each of the $k-1$ smaller classes contains an edge.
Thus $K_{2k+1}$ shows that the coefficient $k/2$ in~\eqref{eq:main} is best possible.

Since $\sum_{i=1}^k e(V_i)=m-e(V_1,\ldots,V_k)$, it is natural to ask how large a $k$-cut we can find under the additional requirement that each class contain few edges.

Let $h(m)=\sqrt{2m+1/4}-1/2$.
Edwards~\cite{Edwards,Edwards75} proved that every graph with $m$ edges has a cut of size at least $m/2+h(m)/4$.
Extending this result to $k$-cuts, Bollob\'as and Scott~\cite{BScut} proved that $V(G)$ has a partition $V_1,\ldots,V_k$ such that
\begin{equation}\label{eq:cut}
 e(V_1,\ldots,V_k)\ge \frac{k-1}{k}m+\frac{k-1}{2k}h(m)-\frac{(k-2)^2}{8k}.
\end{equation}
Earlier, Bollob\'as and Scott~\cite{BS99} proved that every graph with $m$ edges has a $k$-partition satisfying
\begin{equation}\label{eq:class}
 e(V_i)\le \frac{m}{k^2}+\frac{k-1}{2k^2}h(m)
 \quad\text{for every }1\le i\le k.
\end{equation}
For $k=2$, they further showed that there is a bipartition satisfying both~\eqref{eq:cut} and~\eqref{eq:class}.

For $k\ge3$, Bollob\'as and Scott~\cite{BS02} asked whether every graph has a $k$-partition satisfying~\eqref{eq:class} and
\[
 e(V_1,\ldots,V_k)\ge \frac{k-1}{k}m+\frac{k-1}{2k}h(m)-O(k^2).
\]
Under the condition~\eqref{eq:class}, Xu and Yu~\cite{XY09} first obtained the lower bound $(k-1)m/k+h(m)/(2k)$ on the size of the cut.
They later answered the question in the affirmative by showing that the error term can be taken to be $17k/8$~\cite{XY11}.
Liu and Xu~\cite{LX} improved this error term to $(k-2)^2/(2(k-1))$.

In view of the result for $k=2$, one may further ask whether~\eqref{eq:cut} and~\eqref{eq:class} hold simultaneously for some $k$-partition.
In this direction, Fan, Hou and Zeng~\cite{FHZ} proved that every graph has a $k$-partition satisfying~\eqref{eq:cut} and
\[
 e(V_i)\le \frac{m}{k^2}+\frac{k-1}{2k^2}h(m)+\frac23
 \quad\text{for every }1\le i\le k.
\]
Liu and Xu~\cite{LXnote} reduced the additive term $2/3$ to $3/8-(7k-4)/(8k^2)$.
For $d$-regular graphs with $k\nmid d$ and $m\ge 9k^4(k-2)^2/128$, Liu and Xu~\cite{LX} proved that both~\eqref{eq:cut} and~\eqref{eq:class} hold for the same partition.
Kuang and Wang~\cite{KW} obtained both bounds for $k\ge3$ and $m<2k^2$.
For $k=3$, they further proved that every graph has a partition satisfying~\eqref{eq:class} and $e(V_1,V_2,V_3)\ge 2m/3+h(m)/3$.

The last result also implies that $c(3)=3/2$.
Indeed, substituting $m-e(V_1,\ldots,V_k)$ for $\sum_{i=1}^k e(V_i)$ in~\eqref{eq:largest}, we see that~\eqref{eq:main} is equivalent to
\begin{equation}\label{eq:link}
 \frac{k-1}{k}m+\frac{k-1}{2k}h(m)-e(V_1,\ldots,V_k)
 \le k\left(\frac{m}{k^2}+\frac{k-1}{2k^2}h(m)-\max_{1\le i\le k}e(V_i)\right).
\end{equation}
For the $3$-partition obtained by Kuang and Wang, the left hand side of~\eqref{eq:link} is nonpositive, while the right hand side is nonnegative.

For $k\ge4$, however, the left hand side of~\eqref{eq:link} may be positive even for a maximum $k$-cut.
To see this, let $G=K_{kd+2}$, where $d\ge1$.
By the same argument as in~\eqref{eq:clique}, every maximum $k$-cut of $G$ has two classes of size $d+1$ and $k-2$ classes of size $d$.
Since $h(m)=kd+1$, the size of such a cut is
\[
 m-k\binom d2-2d
 =\frac{k-1}{k}m+\frac{k-1}{2k}h(m)-\frac{k-3}{2k}.
\]
Thus the left hand side of~\eqref{eq:link} is at least $(k-3)/(2k)$ for every $k$-partition of $G$.
Hence, for any partition satisfying~\eqref{eq:main}, the upper bound in~\eqref{eq:class} must exceed $\max_i e(V_i)$ by at least $(k-3)/(2k^2)$.

Our next result shows that the partition in Theorem~\ref{thm:main} can be chosen to satisfy both~\eqref{eq:cut} and~\eqref{eq:class}.
Moreover, for $m\ge\binom{k+1}{2}$, we determine the smallest constant that can replace $(k-2)^2/(8k)$ in~\eqref{eq:cut}.

\begin{theorem}\label{thm:joint}
Let $k\ge2$ be an integer and let $G$ be a graph with $m$ edges.
If $m\ge\binom{k+1}{2}$, then the partition in Theorem~\ref{thm:main} can be chosen so that
\begin{align}
 e(V_i)&\le \frac{m}{k^2}+\frac{k-1}{2k^2}h(m)
 \quad\text{for every }1\le i\le k,\label{eq:partbound}\\
 e(V_1,\ldots,V_k)&\ge \frac{k-1}{k}m+\frac{k-1}{2k}h(m)
 -\frac{1}{2k}\left\lfloor\frac{(k-2)^2}{4}\right\rfloor.
 \label{eq:cutbound}
\end{align}
Moreover, we may require the following two assertions to hold for this partition, again disregarding isolated vertices.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,
                  topsep=4pt,itemsep=3pt,parsep=0pt]
\item Equality holds in~\eqref{eq:partbound} for some $1\le i\le k$ if and only if $G=K_{kd+1}$ for some positive integer $d$.

\item Equality holds in~\eqref{eq:cutbound} if and only if $G$ is a complete graph of order $kd+\lfloor k/2\rfloor$ or $kd+\lceil k/2\rceil$ for some positive integer $d$.
\end{enumerate}
For each of these complete graphs, the corresponding bound is best possible.

If $m<\binom{k+1}{2}$, then the partition can be chosen so that $e(V_1,\ldots,V_k)=m$.
In either case, such a partition can be found in polynomial time by a deterministic algorithm.
\end{theorem}

Note that the lower bound in~\eqref{eq:cutbound} coincides with that in~\eqref{eq:cut} when $k$ is even and improves it by $1/(8k)$ when $k$ is odd.
Since $2m=h(m)(h(m)+1)$, the right hand side of~\eqref{eq:cut} is
\[
 m-\frac{1}{2k}\left(h(m)-\frac{k-2}{2}\right)^2\le m.
\]
Hence, if $m<\binom{k+1}{2}$, the partition into independent sets in Theorem~\ref{thm:joint} also satisfies both~\eqref{eq:cut} and~\eqref{eq:class}.
However, the assumption on $m$ in~\eqref{eq:cutbound} cannot be omitted, since for $k=5$ and $m=2$ the right hand side of~\eqref{eq:cutbound} is greater than $m$.

As a consequence of Theorem~\ref{thm:main}, we obtain the following result on the two coefficients in~\eqref{eq:main}.

\begin{corollary}\label{cor:weights}
Let $k\ge2$ be an integer and let $\alpha\ge\beta\ge0$ be real numbers.
Every graph $G$ with $m$ edges has a $k$-partition $V_1,\ldots,V_k$ satisfying $\alpha e(V_i)+\beta\sum_{j\ne i}e(V_j)\le m$ for every $1\le i\le k$ if and only if
\[
 \alpha\le\binom{k+1}{2}
 \quad\text{and}\quad
 \alpha+(k-1)\beta\le k^2.
\]
Moreover, for each graph $G$, the same partition satisfies the inequality for all such pairs $(\alpha,\beta)$.
\end{corollary}

\section{An initial partition}

Throughout this section, we assume that $k\ge2$ and $m\ge\binom{k+1}{2}$.
We first find a $k$-partition satisfying~\eqref{eq:cutbound} and then consider two operations on this partition.
We may either move a vertex from one class to another or exchange two vertices in distinct classes.
A move or an exchange \emph{improves} the partition if it increases the size of the cut, or if it leaves the size of the cut unchanged and decreases $\sum_i e(V_i)^2$.

Throughout the proof, let $t=h(m)/k$, so that $m=\binom{kt+1}{2}$, where $\binom{x}{2}=x(x-1)/2$ for real $x$.
We shall need the following standard coloring lemma.

\begin{lemma}[Matula and Beck~\cite{MB}]\label{lem:color}
Let $D$ be a nonnegative integer.
If every nonempty subgraph of a graph $G$ has a vertex of degree at most $D$, then $G$ has a proper coloring with at most $D+1$ colors.
Such a coloring can be found in polynomial time by successively deleting a vertex of minimum degree and then coloring the vertices greedily in the reverse order of deletion.
\end{lemma}

\begin{lemma}\label{lem:start}
Suppose that $m\ge\binom{k+1}{2}$ and let $d=\lfloor t\rfloor$.
Then there is a $k$-partition $V_1,\ldots,V_k$ satisfying~\eqref{eq:cutbound} and
\begin{equation}\label{eq:start}
 \sum_{i=1}^k e(V_i)\le \frac{m}{k}-\frac{k-1}{2}d.
\end{equation}
We may further require that no move or exchange improves the partition.
Moreover, the inequality in~\eqref{eq:cutbound} is strict unless $G$ is one of the extremal graphs in Theorem~\ref{thm:joint}(ii).

Suppose further that $G$ contains no $K_{kd+1}$.
If $m=\binom{kd+1}{2}$, or if $k\ge3$ and $m=\binom{kd+1}{2}+1$, then
\begin{equation}\label{eq:strict}
 \sum_{i=1}^k e(V_i)< k\binom d2+d.
\end{equation}
\end{lemma}

\begin{proof}
We follow the averaging argument of Bollob\'as and Scott~\cite{BScut} and Kuang and Wang~\cite{KW}.
To obtain the strict inequalities, we shall use one fewer color in certain cases.

Let $N=\lfloor kt\rfloor+1=kd+r$, where $1\le r\le k$.
Since $\binom N2\le m<\binom{N+1}{2}$, no subgraph of $G$ has minimum degree at least $N$.
Indeed, such a subgraph would have at least $N+1$ vertices and hence at least $\binom{N+1}{2}$ edges.
By Lemma~\ref{lem:color}, $G$ has a proper coloring with colors from $\{1,\ldots,N\}$.

We divide the $N$ colors uniformly at random into $r$ groups of size $d+1$ and $k-r$ groups of size $d$.
For $1\le i\le k$, let $V_i$ consist of all vertices whose colors belong to the $i$th group.
Since the two ends of each edge have distinct colors, the probability that they belong to the same class is the proportion of pairs of colors lying in the same group.
Thus the expected value of $\sum_i e(V_i)$ is
\begin{equation}\label{eq:average}
 \frac{2m}{N(N-1)}\left(k\binom d2+rd\right)
 =\frac mk-\frac{2m}{N(N-1)}
 \left(\frac{(k-1)d}{2}+\frac{r(r-1)}{2k}\right).
\end{equation}
As $2m\ge N(N-1)$, this is at most the right hand side of~\eqref{eq:start}.
To prove~\eqref{eq:cutbound}, note that $d\ge1$ and $N\le 2kd$.
Hence
\[
 \frac{2m}{N(N-1)}
 =1+\frac{(kt-N+1)(kt+N)}{N(N-1)}
 \ge 1+\frac{2(kt-N+1)}N
 \ge 1+\frac{kt-N+1}{kd},
\]
with strict inequality if $m>\binom N2$.
Applying this estimate to the term containing $d$ in~\eqref{eq:average} and using $2m\ge N(N-1)$ for the term containing $r$, we see that the expectation is at most
\begin{align}
 &\frac mk-\frac{(k-1)d}{2}-\frac{(k-1)(kt-N+1)}{2k}-\frac{r(r-1)}{2k}\notag\\
 &\qquad=\frac mk-\frac{k-1}{2}t+\frac{(r-1)(k-1-r)}{2k}.\label{eq:residue}
\end{align}
The product $(r-1)(k-1-r)$ has maximum $\lfloor(k-2)^2/4\rfloor$, attained precisely at the integers nearest to $k/2$.
This proves~\eqref{eq:cutbound}, with strict inequality unless $m=\binom N2$ and $r$ is one of these integers.

Suppose now that $m=\binom N2$ and $G$ contains no $K_N$.
If some subgraph of $G$ had minimum degree at least $N-1$, then it would have exactly $N$ vertices and contain all $m$ edges of $G$.
This would imply that $G$ contains a $K_N$, a contradiction.
Hence, by Lemma~\ref{lem:color}, we may use $N-1$ colors.
Reducing the size of one group from $d+1$ to $d$ decreases the expectation in~\eqref{eq:average} by
\[
 k\binom d2+rd-\frac{N}{N-2}\left(k\binom d2+(r-1)d\right)
 =\frac{d(k-r)}{N-2}.
\]
This quantity is positive for $r<k$, in particular when $r$ is an integer nearest to $k/2$.
Thus the inequality in~\eqref{eq:cutbound} is strict unless the nonisolated vertices of $G$ induce one of the complete graphs in Theorem~\ref{thm:joint}(ii).
For $r=1$, the original expectation in~\eqref{eq:average} is $k\binom d2+d$, so this also proves~\eqref{eq:strict} when $m=\binom{kd+1}{2}$.

Finally, suppose that $k\ge3$, $m=\binom{kd+1}{2}+1$ and $G$ contains no $K_{kd+1}$.
Then any subgraph of minimum degree at least $kd$ would have at least $kd+2$ vertices and hence at least $\binom{kd+1}{2}+kd/2>m$ edges, a contradiction.
Lemma~\ref{lem:color} allows us to use $kd$ colors, which we divide uniformly at random into $k$ groups of size $d$.
In this case, the expected value of $\sum_i e(V_i)$ is
\[
 m\frac{d-1}{kd-1}
 =k\binom d2+d-\frac{d(k-2)+1}{kd-1}<k\binom d2+d.
\]

We now choose a partition for which $\sum_i e(V_i)$ is at most the smallest of the applicable expectations.
We then perform improving moves and exchanges as long as possible.
This process terminates, since at each step the pair $(\sum_i e(V_i),\sum_i e(V_i)^2)$ decreases in lexicographic order.
As the size of the cut never decreases, the resulting partition satisfies all the required inequalities.
\end{proof}

For disjoint subsets $X,Y$ of $V(G)$, let $e(X,Y)$ denote the number of edges joining $X$ and $Y$.
For $v\in V(G)$, we write $d_X(v)$ for the number of neighbors of $v$ in $X$.
If $X$ and $Y$ are distinct classes of the partition in Lemma~\ref{lem:start}, then
\begin{equation}\label{eq:local}
 d_Y(u)\ge d_X(u)\qquad (u\in X),
\end{equation}
since otherwise moving $u$ from $X$ to $Y$ would increase the size of the cut.
Summing~\eqref{eq:local} over all $u\in X$, we obtain $e(X,Y)\ge2e(X)$.
The following lemma will be used when the two sides of this inequality differ by at most one.

\begin{lemma}\label{lem:swap}
Let $X$ and $Y$ be distinct classes of the partition in Lemma~\ref{lem:start}.
If $e(X)>0$ and $e(X,Y)\le2e(X)+1$, then the nonisolated vertices of $G[X]$ induce $K_{r+1}$ and $e(Y)=\binom r2$ for some integer $r\ge1$.
\end{lemma}

\begin{proof}
Let $A=\{u\in X:d_Y(u)=d_X(u)\}$.
By~\eqref{eq:local}, each summand in
\[
 \sum_{u\in X}\bigl(d_Y(u)-d_X(u)\bigr)=e(X,Y)-2e(X)\le1
\]
is a nonnegative integer.
It follows that $|X\setminus A|\le1$.
Let $R$ be the set of vertices in $Y$ having a neighbor in $A$, and let $r=|R|$.
Since $e(X)>0$, at least one end of an edge of $G[X]$ belongs to $A$.
By the definition of $A$, this vertex also has a neighbor in $Y$, and hence $r\ge1$.

We first show that every edge of $G[Y]$ has both ends in $R$.
Let $u\in X$ and $v\in Y$ be adjacent.
By the choice of the partition, exchanging $u$ and $v$ cannot increase the size of the cut.
Since $uv$ remains in the cut, it follows that
\[
 d_Y(u)-d_X(u)+d_X(v)-d_Y(v)\ge2.
\]
For each $v\in R$, we may choose $u\in A$ adjacent to $v$, and the above inequality implies that $d_X(v)-d_Y(v)\ge2$.
Now let $v\in Y\setminus R$.
Every neighbor of $v$ in $X$ belongs to $X\setminus A$, so $d_X(v)\le1$.
If $d_X(v)=0$, then $d_Y(v)=0$ by~\eqref{eq:local}.
If $d_X(v)=1$, then its unique neighbor $u$ in $X$ satisfies $d_Y(u)-d_X(u)=1$, and the above inequality again implies that $d_Y(v)=0$.
This proves our assertion.
In particular, $e(Y)\le\binom r2$ and
\[
 2e(X)+1-2e(Y)\ge e(X,Y)-2e(Y)
 =\sum_{v\in Y}\bigl(d_X(v)-d_Y(v)\bigr)\ge2r.
\]
As $e(X)-e(Y)$ is an integer, it follows that $e(X)-e(Y)\ge r$.

On the other hand, for any $u\in A$ with $d_X(u)>0$, moving $u$ from $X$ to $Y$ leaves the size of the cut unchanged.
By the choice of the partition, this move cannot decrease $\sum_i e(V_i)^2$.
Thus the change in this sum satisfies
\[
 2d_X(u)\bigl(d_X(u)-e(X)+e(Y)\bigr)\ge0.
\]
Since all the neighbors of $u$ in $Y$ belong to $R$, it follows that
\[
 r\le e(X)-e(Y)\le d_X(u)=d_Y(u)\le r.
\]
Hence equality holds throughout.
In particular, $e(X)=e(Y)+r\le\binom{r+1}{2}$, and every nonisolated vertex of $G[X]$ in $A$ has degree $r$ in $G[X]$.

It follows that $G[X]$ has at least $r+1$ nonisolated vertices.
If there were more than $r+1$, then at least $r+1$ of them would belong to $A$, and we would have $2e(X)>r(r+1)$, a contradiction.
Thus $G[X]$ has exactly $r+1$ nonisolated vertices, of which at least $r$ have degree $r$.
These $r+1$ vertices induce $K_{r+1}$, and consequently $e(Y)=\binom{r+1}{2}-r=\binom r2$.
\end{proof}

\section{Proofs of Theorems~\ref{thm:main} and~\ref{thm:joint}}

\subsection{Choosing the first vertex class}

In the partition of Lemma~\ref{lem:start}, we choose a class $X$ with $e(X)=\max_i e(V_i)$.
Following Xu and Yu~\cite{XY09,XY11}, we shall take a subset $A$ of $X$ as the first class and apply induction to $G-A$.
Since $h(m)=kt$, the upper bound in~\eqref{eq:partbound} is
\[
 B=\binom{t+1}{2}=\frac{m}{k^2}+\frac{k-1}{2k^2}h(m).
\]
If $e(X)<B$, then the initial partition already satisfies~\eqref{eq:partbound}.
Even in this case, we may have to delete some vertices from $X$ to obtain~\eqref{eq:main}.
The following lemma allows us to treat both possibilities for $e(X)$ in the same way.

\begin{lemma}\label{lem:choose}
Suppose that $m\ge\binom{k+1}{2}$ and that the nonisolated vertices of $G$ do not induce $K_{kd+1}$ for any integer $d\ge1$.
Suppose further that either $e(X)\ge B$, or $0<B-e(X)\le (k-1)/(2k)$ and the nonisolated vertices of $G[X]$ do not induce a complete graph.
Then there exists a subset $A$ of $X$ such that, with $q=|E(G-A)|$, we have
\begin{align}
 e(A)&\le B-\frac12,\qquad h(q)<(k-1)t,\label{eq:three}\\
 e(A)+\frac{q}{k-1}&\le\frac mk-\frac{h(m)-h(q)}2,\label{eq:sum}\\
 e(A)+\frac{2q}{k-1}&\le\frac{2m}{k}-\lceil B\rceil.\label{eq:residual}
\end{align}
\end{lemma}

\begin{proof}
If $e(X)\le B$, we take $Z=X$.
Otherwise, starting with $G[X]$, we successively delete a vertex of minimum positive degree until at most $B$ edges remain.
In this case, let $Z$ be the set of vertices remaining just before the last deletion.
Write $e(Z)=B+s$ and let $\delta$ be the minimum positive degree in $G[Z]$.
Since the last deletion removes $\delta$ edges when $e(X)>B$, the choice of $Z$ and the hypothesis on $e(X)$ imply that
\[
 -\frac{k-1}{2k}\le s\le\delta.
\]

For each $v\in Z$, let $f(v)=d_G(v)-k\,d_Z(v)$.
By~\eqref{eq:local}, $d_G(v)\ge k\,d_X(v)$ and hence $f(v)\ge k\,d_{X\setminus Z}(v)\ge0$.
If $Z\ne X$, then the last vertex deleted in passing from $X$ to $Z$ has a neighbor in $Z$.
It follows that $\sum_{v\in Z}f(v)\ge k$.
If $Z=X$ and the nonisolated vertices of $G[X]$ do not induce a complete graph, then by Lemma~\ref{lem:swap}, $e(X,Y)\ge2e(X)+2$ for every other class $Y$.
Summing over all such $Y$, we obtain $\sum_{v\in Z}f(v)\ge2(k-1)$.

We shall choose a set $W$ of one or two vertices of $Z$ and take $A=Z\setminus W$.
To see how the choice of $W$ affects $q$, note that $\sum_{v\in A}d_Z(v)=e(A)+e(Z)-e(W)$.
Counting the edges of $G$ incident with $A$, we obtain
\begin{align*}
 q&=m-\sum_{v\in A}d_G(v)+e(A)\\
  &=m-(k-1)e(A)-k\bigl(e(Z)-e(W)\bigr)-\sum_{v\in A}f(v).
\end{align*}
Let $z=k(s-e(W))+\sum_{v\in A}f(v)$.
Since $m-(2k-1)B=\binom{(k-1)t}{2}$, it follows that
\begin{equation}\label{eq:q}
 q=\binom{(k-1)t}{2}+(k-1)\bigl(B-e(A)\bigr)-z.
\end{equation}
In particular,
\begin{align}
 \binom{(k-1)t+1}{2}-q&=(k-1)\bigl(t-B+e(A)\bigr)+z,\label{eq:diff}\\
 \frac{2m}{k}-e(A)-\frac{2q}{k-1}&=t+e(A)+\frac{2z}{k-1}.\label{eq:gain}
\end{align}

We first choose $W$ so that~\eqref{eq:three} and~\eqref{eq:residual} hold and, in addition,
\begin{equation}\label{eq:extra}
 z\ge\frac{k-1}{2}
 \quad\text{or}\quad
 \binom{(k-1)t+1}{2}-q\le2z.
\end{equation}
We shall then deduce~\eqref{eq:sum} from~\eqref{eq:three}, \eqref{eq:q} and~\eqref{eq:extra}.

We claim that the two smallest positive degrees of $G[Z]$, counted with multiplicity, are both at most $h(e(Z))$.
Indeed, if both are equal to $\delta$, then $e(Z)\ge\binom{\delta+1}{2}$ and the claim follows.
Otherwise, let $\delta'>\delta$ be the second smallest positive degree.
Apart from the unique vertex of degree $\delta$, there are at least $\delta'$ nonisolated vertices in $G[Z]$.
If there were exactly $\delta'$, then each of them would be adjacent to the vertex of degree $\delta$, a contradiction.
Hence at least $\delta'+1$ vertices have degree at least $\delta'$, and so $e(Z)\ge\binom{\delta'+1}{2}$.
This proves the claim.

We distinguish the following two cases.

\case{1}$\delta-s\ge1/2$.
List the nonisolated vertices of $G[Z]$ in nondecreasing order of degree.
Of the first two vertices, we choose one, say $u$, for which $f(u)$ is minimum, and take $W=\{u\}$.
Then $B-e(A)=d_Z(u)-s\ge1/2$.
By the choice of $u$, $f(u)\le\frac12\sum_{v\in Z}f(v)$, and hence
\begin{equation}\label{eq:surplus}
 z\ge ks+\frac12\sum_{v\in Z}f(v).
\end{equation}

Suppose first that $s<0$.
Then $Z=X$, and by the hypothesis of the lemma the nonisolated vertices of $G[X]$ do not induce a complete graph.
Thus $\sum_{v\in Z}f(v)\ge2(k-1)$, and it follows from~\eqref{eq:surplus} that $z\ge ks+k-1\ge(k-1)/2$.
Since $d_Z(u)\le h(e(Z))<t$ and $s>-1/2$, we have $B-e(A)<t+1/2$.
By~\eqref{eq:diff}, $q<\binom{(k-1)t+1}{2}$, or equivalently $h(q)<(k-1)t$.
Moreover, as $B-1<e(Z)<B$, the right hand side of~\eqref{eq:gain} is at least
\[
 t+e(Z)-d_Z(u)+1>e(Z)+1=\lceil B\rceil.
\]
This proves~\eqref{eq:residual} when $s<0$.

We may now suppose that $s\ge0$.
Since $\binom{t+2s+1}{2}-\binom{t+1}{2}=s(2t+2s+1)\ge s$, it follows that $d_Z(u)\le h(e(Z))\le t+2s$.
Together with~\eqref{eq:surplus}, this implies that
\[
 t+e(A)+\frac{2z}{k-1}
 \ge e(Z)-2s+\frac{2ks}{k-1}\ge e(Z)\ge\lceil B\rceil.
\]
Thus~\eqref{eq:residual} follows from~\eqref{eq:gain}.
Moreover, $B-e(A)=d_Z(u)-s\le t+s$.
It follows from~\eqref{eq:diff} and~\eqref{eq:surplus} that
\[
 \binom{(k-1)t+1}{2}-q
 \ge z-(k-1)s\ge s+\frac12\sum_{v\in Z}f(v).
\]
If $Z\ne X$, or if $Z=X$ and the nonisolated vertices of $G[X]$ do not induce a complete graph, then $\sum_{v\in Z}f(v)\ge k$.
Hence $h(q)<(k-1)t$ and, by~\eqref{eq:surplus}, $z\ge(k-1)/2$.

It remains to consider the case where $Z=X$ and the nonisolated vertices of $G[X]$ induce a complete graph.
Then $e(Z)=\binom{d_Z(u)+1}{2}\ge B$, and hence $d_Z(u)\ge t$.
For $s>0$, the preceding lower bound on $\binom{(k-1)t+1}{2}-q$ is positive.
We claim that it is also positive for $s=0$.
Indeed, in this case $t=d_Z(u)$ is an integer and $m=\binom{kt+1}{2}$.
Thus $G$ contains no $K_{kt+1}$, since otherwise all its edges would belong to this complete graph, contrary to our hypothesis.
If $\sum_{v\in X}f(v)=0$, then by~\eqref{eq:local}, $e(X,Y)=2e(X)$ for every other class $Y$.
By Lemma~\ref{lem:swap}, we would have $e(Y)=\binom t2$ for all such $Y$, and hence $\sum_i e(V_i)=k\binom t2+t$, contrary to~\eqref{eq:strict}.
Thus $\sum_{v\in X}f(v)>0$ when $s=0$.
In either case, using~\eqref{eq:diff}, $z\ge ks$ and $d_Z(u)\ge t$, we obtain
\[
 0<\binom{(k-1)t+1}{2}-q
 =(k-1)\bigl(t-d_Z(u)+s\bigr)+z\le2z.
\]
Hence~\eqref{eq:three} and~\eqref{eq:extra} also hold in this case.

\case{2}$\delta-s<1/2$.
In this case, $s>\delta-1/2\ge1/2$.
We shall choose $W$ so that
\begin{equation}\label{eq:chooseW}
 s+\frac12\le e(Z)-e(A)\le t+2s-e(W)
 \quad\text{and}\quad s-e(W)>\frac12.
\end{equation}
If there is a unique vertex of degree $\delta$, let $W$ consist of a vertex of the second smallest positive degree.
Its degree is at least $\delta+1\ge s+1$ and at most $h(e(Z))\le t+2s$, as required.
If $\delta\ge2$ and at least two vertices have degree $\delta$, we choose two such vertices to form $W$.
Then $e(Z)-e(A)=2\delta-e(W)$.
Since $\delta\ge s$ and $e(W)\le1$, we have $2\delta-e(W)\ge s+1$ and $s-e(W)>\delta-3/2\ge1/2$.
Together with $2\delta<2s+1\le2s+t$, this proves~\eqref{eq:chooseW}.

Finally, suppose that at least two vertices have degree one.
If two of them are nonadjacent, let $W$ consist of these two vertices.
Then $e(Z)-e(A)=2$ and $e(W)=0$, so~\eqref{eq:chooseW} follows from $1/2<s\le1$ and $t\ge1$.
Otherwise, there are exactly two vertices of degree one and they form an isolated edge.
Since $e(Z)>B\ge1$, the graph obtained by deleting this edge still has at least one edge.
We choose a vertex of minimum positive degree in the remaining graph and take it as the only member of $W$.
Its degree in $G[Z]$ is at least $2$ and at most $h(e(Z)-1)\le t+2s$, and so~\eqref{eq:chooseW} holds.

By~\eqref{eq:chooseW}, $1/2\le B-e(A)\le t+s-e(W)$ and $z\ge k(s-e(W))>(k-1)/2$.
It follows from~\eqref{eq:diff} that $\binom{(k-1)t+1}{2}-q\ge s-e(W)>0$.
Thus~\eqref{eq:three} and~\eqref{eq:extra} hold.
To verify~\eqref{eq:residual}, note that the right hand side of~\eqref{eq:gain} satisfies
\[
 t+e(A)+\frac{2z}{k-1}
 \ge e(Z)-e(W)+\frac{2(s-e(W))}{k-1}\ge\lceil B\rceil,
\]
since $e(Z)-e(W)=B+s-e(W)$ is an integer greater than $B$.
This completes the choice of $W$ in both cases.

It remains to prove~\eqref{eq:sum}.
By~\eqref{eq:q}, $e(A)+q/(k-1)=m/k-t/2-z/(k-1)$.
Since $h(m)=kt$, it suffices to show that
\begin{equation}\label{eq:last}
 2z\ge(k-1)\bigl((k-1)t-h(q)\bigr).
\end{equation}
Suppose first that $h(q)\ge(k-1)t-1$.
If $2z\ge k-1$, then~\eqref{eq:last} follows immediately.
Otherwise, by~\eqref{eq:extra} and $t\ge1$,
\[
 2z\ge\binom{(k-1)t+1}{2}-q
 =\frac{((k-1)t-h(q))((k-1)t+h(q)+1)}{2}
 \ge(k-1)\bigl((k-1)t-h(q)\bigr).
\]
Finally, if $h(q)<(k-1)t-1$, then~\eqref{eq:q} and $B-e(A)\ge1/2$ imply that
\begin{align*}
 2z&=2(k-1)(B-e(A))+\bigl((k-1)t-1-h(q)\bigr)\bigl((k-1)t+h(q)\bigr)\\
 &\ge k-1+(k-1)\bigl((k-1)t-1-h(q)\bigr),
\end{align*}
which also implies~\eqref{eq:last}.
\end{proof}

\subsection{Induction on the number of classes}

We now prove the existence of the partition in Theorems~\ref{thm:main} and~\ref{thm:joint} by induction on $k$.
For $k=1$, the inequalities in~\eqref{eq:main}, \eqref{eq:partbound} and~\eqref{eq:cutbound} all hold with equality.
Let $k\ge2$ and suppose that the assertion holds for $k-1$.

If $m<\binom{k+1}{2}$, then every nonempty subgraph of $G$ has a vertex of degree at most $k-1$.
By Lemma~\ref{lem:color}, $V(G)$ has a partition into $k$ independent sets, as required.
Hence we may assume that $m\ge\binom{k+1}{2}$.
If the nonisolated vertices of $G$ induce $K_{kd+1}$, we partition them into classes of sizes $d+1,d,\ldots,d$ and distribute the isolated vertices arbitrarily.
In this case, $t=d$ and~\eqref{eq:main} follows from~\eqref{eq:clique}.
Moreover, the largest class of the complete graph contains $\binom{d+1}{2}=B$ edges, and the classes together contain $k\binom d2+d=m/k-(k-1)t/2$ edges.
Thus~\eqref{eq:partbound} and~\eqref{eq:cutbound} hold, and the latter inequality is strict for $k\ge4$.

We may therefore suppose that the nonisolated vertices of $G$ do not induce $K_{kd+1}$ for any $d\ge1$.
As in the preceding subsection, let $V_1,\ldots,V_k$ be a partition as in Lemma~\ref{lem:start}, and let $X$ be a class with $e(X)=\max_i e(V_i)$.
It follows from~\eqref{eq:cutbound} and the definition of $B$ that
\begin{equation}\label{eq:ind}
 \sum_{i=1}^k e(V_i)
 \le\frac mk-\frac{k-1}{2}t+\frac{(k-2)^2}{8k}
 =\frac{2m}{k}-kB+\frac{(k-2)^2}{8k}.
\end{equation}
Suppose first that $e(X)<B$.
As the initial partition satisfies~\eqref{eq:partbound} and~\eqref{eq:cutbound}, it remains to estimate the expression in~\eqref{eq:largest}.
We distinguish two cases.

\case{1}$e(X)=\binom{j+1}{2}$ for some integer $j\ge0$.
Since $j<t$, we have $j\le\lfloor t\rfloor$ and $\ell=m-\binom{kj+1}{2}\ge1$.
It follows from~\eqref{eq:start} that
\[
 \sum_{i=1}^k e(V_i)\le\frac mk-\frac{k-1}{2}j
 =k\binom j2+j+\frac{\ell}{k}.
\]
As the sum is an integer, we may replace $\ell/k$ by $\lfloor\ell/k\rfloor$.
Using~\eqref{eq:clique} with $d=j$, we obtain
\[
 \frac k2\left(\sum_{i=1}^k e(V_i)+k e(X)\right)
 \le m-\ell+\frac k2\left\lfloor\frac{\ell}{k}\right\rfloor
 \le m-\frac{\ell}{2}.
\]
For $\ell=1$, the first upper bound is $m-1$, and for $\ell\ge2$, the second is at most $m-1$.
Moreover, if $k\ge3$, then the first bound is $m-2$ for $\ell=2$, while the second is strictly less than $m-1$ for $\ell\ge3$.

It remains to consider the possibility of equality when $k\ge3$ and $\ell=1$.
In this case, $j=\lfloor t\rfloor\ge1$, since $\binom{kj+1}{2}<m<\binom{k(j+1)+1}{2}$.
If $G$ contains no $K_{kj+1}$, then by~\eqref{eq:strict}, $\sum_i e(V_i)<k\binom j2+j$.
Together with~\eqref{eq:clique}, this implies that the expression in~\eqref{eq:largest} is strictly less than $m-1$.
Otherwise, $G$ has exactly one edge outside the copy of $K_{kj+1}$.
Deleting this edge leaves $K_{kj+1}$ and possibly some isolated vertices.

\case{2}$e(X)$ is not of the form $\binom{j+1}{2}$ for an integer $j\ge0$.
If $k=2$, then~\eqref{eq:ind} and $e(X)<B$ imply that $\sum_i e(V_i)+2e(X)<m$.
Since the left hand side is an integer, the initial partition has the required properties.
For $k\ge3$, the initial partition also suffices if the expression in~\eqref{eq:largest} is strictly less than $m-1$.
We may therefore assume that $k\ge3$ and this expression is at least $m-1$.
It follows from~\eqref{eq:ind} that
\[
 \frac{2(m-1)}k\le\sum_{i=1}^k e(V_i)+k e(X)
 \le\frac{2m}k-k\bigl(B-e(X)\bigr)+\frac{(k-2)^2}{8k}.
\]
Hence
\[
 0<k\bigl(B-e(X)\bigr)\le\frac{(k-2)^2+16}{8k}\le\frac{k-1}{2},
\]
where the last inequality follows from $3k^2\ge20$.
By the assumption of Case~2, the nonisolated vertices of $G[X]$ do not induce a complete graph.
Thus the hypotheses of Lemma~\ref{lem:choose} are satisfied.

Since Lemma~\ref{lem:choose} also applies when $e(X)\ge B$, we may treat this case and the remaining part of Case~2 together.

We choose $A$ as in Lemma~\ref{lem:choose} and let $W_1=A$ and $q=|E(G-A)|$.
By induction, $V(G-A)$ has a partition $W_2,\ldots,W_k$ satisfying the bounds in both theorems for $k-1$ classes.
In particular, if $q<\binom k2$, we take $W_2,\ldots,W_k$ to be independent sets.
In either case, $e(W_i)\le\binom{h(q)/(k-1)+1}{2}$ for $2\le i\le k$.
Since $h\bigl(\binom{x+1}{2}\bigr)=x$ for $x\ge0$, it follows from~\eqref{eq:three} that
\[
 h(e(W_i))\le\frac{h(q)}{k-1}<t=h(B)\qquad (2\le i\le k).
\]
Thus $e(W_i)<B$ for $2\le i\le k$.
As $e(W_1)=e(A)\le B-1/2$, the inequality in~\eqref{eq:partbound} is strict for every class.

We next verify~\eqref{eq:cutbound}.
If $q<\binom k2$, then
\[
 \sum_{i=1}^k e(W_i)=e(A)<B\le\frac mk-\frac{k-1}{2}t,
\]
where the last inequality follows from $t\ge1$.
If $q\ge\binom k2$, then by~\eqref{eq:sum} and $h(q)<(k-1)t$,
\begin{align*}
 \sum_{i=1}^k e(W_i)-\frac mk+\frac{k-1}{2}t
 &\le\sum_{i=2}^k e(W_i)-\frac q{k-1}+\frac{h(q)-t}{2}\\
 &<\sum_{i=2}^k e(W_i)-\frac q{k-1}+\frac{k-2}{2(k-1)}h(q)\\
 &\le\frac{1}{2(k-1)}\left\lfloor\frac{(k-3)^2}{4}\right\rfloor,
\end{align*}
where the last inequality follows by applying~\eqref{eq:cutbound} to $G-A$.
Recall from~\eqref{eq:residue} that the term subtracted in~\eqref{eq:cutbound} is the maximum of $(r-1)(1-(r+1)/k)/2$ over all integers $1\le r\le k$.
For each fixed $r$, this expression is nondecreasing in $k$, and so is the maximum, since the range of $r$ increases with $k$.
Hence the inequality in~\eqref{eq:cutbound} is strict in either case.

Finally, we verify~\eqref{eq:main} for each $W_i$.
For $i=1$, the strict inequality in~\eqref{eq:cutbound}, together with $e(W_1)\le B-1/2$ and $(k-2)^2/(8k)\le(k-2)/2$, implies that
\[
 \sum_{j=1}^k e(W_j)+k e(W_1)
 <\frac{2m}{k}-kB+\frac{(k-2)^2}{8k}+k\left(B-\frac12\right)
 \le\frac{2m}{k}-1.
\]
For $2\le i\le k$, the induction hypothesis~\eqref{eq:main} applied to $G-A$ yields
\[
 \sum_{j=2}^k e(W_j)+(k-1)e(W_i)\le\frac{2q}{k-1}.
\]
Since $e(W_i)$ is an integer less than $B$, it follows that $e(W_i)\le\lceil B\rceil-1$.
Together with~\eqref{eq:residual}, this implies that
\[
 \sum_{j=1}^k e(W_j)+k e(W_i)
 \le e(A)+\frac{2q}{k-1}+e(W_i)
 \le\frac{2m}{k}-\lceil B\rceil+e(W_i)
 \le\frac{2m}{k}-1.
\]
Multiplying the bound for each $i$ by $k/2$, we obtain~\eqref{eq:main} with $m-k/2$ in place of $m$.
Since $m-k/2\le m-1$, with strict inequality for $k\ge3$, the partition has the required properties.
This completes the induction.

\subsection{The extremal graphs}

The calculation in~\eqref{eq:clique} shows that the bounds in~\eqref{eq:main} and~\eqref{eq:partbound} are best possible for $K_{kd+1}$.
Suppose that deleting an edge of $G$ leaves $K_{kd+1}$ and possibly some isolated vertices.
Since deleting an edge cannot increase any $e(V_i)$, it follows from~\eqref{eq:clique} that the expression in~\eqref{eq:largest} is at least $m-1$ for every $k$-partition of $G$.
The converse for $k\ge3$ and $m>1$ follows from the induction, proving Theorem~\ref{thm:main}(ii).
For $k=2$, a triangle and a disjoint edge show that the improvement by one is also best possible.

It remains to determine when the bound in~\eqref{eq:cutbound} is best possible.
Let $G=K_{kd+r}$, where $d\ge1$ and $1\le r\le k$.
By the same argument as in~\eqref{eq:clique}, a $k$-cut of $G$ is maximum if and only if the sizes of any two classes differ by at most one.
Since $h(m)=kd+r-1$, the size of a maximum $k$-cut is
\begin{equation}\label{eq:completecut}
 m-k\binom d2-rd
 =\frac{k-1}{k}m+\frac{k-1}{2k}h(m)-\frac{(r-1)(k-1-r)}{2k}.
\end{equation}
This is equal to the right hand side of~\eqref{eq:cutbound} if and only if $r=\lfloor k/2\rfloor$ or $r=\lceil k/2\rceil$.
Together with the strict inequalities obtained in the induction, this completes the characterization of the extremal graphs.

In particular, taking $r=1$ in~\eqref{eq:completecut}, we see that the size of a maximum $k$-cut of $K_{kd+1}$ is $(k-1)m/k+(k-1)h(m)/(2k)$.
In the \href{https://yu.math.gatech.edu/Papers/strongform1.pdf}{manuscript} of Xu and Yu~\cite{XY11}, an additional term $(k-2)^2/(8k)$ was subtracted from this expression.

\subsection{Finding the partition}

To make the algorithm deterministic, we fix an ordering of the vertices to break ties.
It takes polynomial time to check whether the nonisolated vertices of $G$ induce a complete graph.
When $m=\binom{kd+1}{2}+1$, deleting each edge in turn and applying the same test determines whether $G$ contains a $K_{kd+1}$.

To find the partition in Lemma~\ref{lem:start}, we use the method of conditional expectations.
For each of the required colorings, obtained by Lemma~\ref{lem:color}, we assign the colors one at a time to the positions in the groups.
At each step, we choose a vacant position minimizing the conditional expectation of $\sum_i e(V_i)$, where the remaining colors are assigned uniformly at random to the remaining positions.
Since the average over all vacant positions is the current conditional expectation, this choice never increases it.

To compute this expectation, let $n_i$ be the number of vacant positions in the $i$th group and let $n=\sum_i n_i$.
An edge with one color in the $i$th group and the other still unassigned contributes $n_i/n$ to the expectation.
If neither color has been assigned, the contribution is $\sum_i n_i(n_i-1)/(n(n-1))$.
If both colors have been assigned, the contribution is one if they lie in the same group and zero otherwise.
Thus each step takes polynomial time.
Among the partitions obtained in this way, we choose one for which the size of the cut is largest.

Recall that each improving move or exchange decreases the pair $(\sum_i e(V_i),\sum_i e(V_i)^2)$ in lexicographic order.
There are at most $(m+1)(m^2+1)$ possible pairs, and all moves and exchanges can be checked in polynomial time.
Thus the procedure in Lemma~\ref{lem:start} takes polynomial time.
The choice of $A$ in Lemma~\ref{lem:choose} requires only degree computations and comparisons involving $h(m)$, which reduce to rational comparisons after checking signs and squaring.
Finally, each step of the induction requires at most one recursive call, with one fewer class.
If $k>|V(G)|$, we simply assign the vertices to distinct classes.
This completes the proof of Theorems~\ref{thm:main} and~\ref{thm:joint}.

\begin{proof}[Proof of Corollary~\ref{cor:weights}]
We first show that both conditions are necessary.
Since some class of every $k$-partition of $K_{k+1}$ contains an edge, we have $\alpha\le\binom{k+1}{2}$.
Now consider $K_{kd}$, where $d\ge2$.
Summing the inequalities over all $1\le i\le k$ and using $\sum_i e(V_i)\ge k\binom d2$, we obtain $(\alpha+(k-1)\beta)\binom d2\le\binom{kd}{2}$.
Dividing by $\binom d2$ and letting $d$ tend to infinity yields $\alpha+(k-1)\beta\le k^2$.

Conversely, we choose a partition $V_1,\ldots,V_k$ as in Theorem~\ref{thm:main} and assume, without loss of generality, that $e(V_1)=\max_i e(V_i)$.
Since $\alpha\ge\beta$, it suffices to prove the inequality for $i=1$.
By the second condition,
\[
 \alpha e(V_1)+\beta\sum_{j=2}^k e(V_j)
 \le\alpha e(V_1)+\frac{k^2-\alpha}{k-1}\sum_{j=2}^k e(V_j).
\]
Since $\sum_{j=2}^k e(V_j)\le(k-1)e(V_1)$, the right hand side is nondecreasing in $\alpha$.
Thus, by the first condition, it suffices to take $\alpha=\binom{k+1}{2}$, in which case the desired inequality follows from~\eqref{eq:main}.
As the choice of the partition is independent of $\alpha$ and $\beta$, the last assertion follows as well.
\end{proof}

\section*{Declaration on the Use of AI}
The authors used ChatGPT (GPT-6.3) to assist in discussing proof strategies, checking proofs, and improving exposition.


\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{2pt}
\bibitem{BS93}
B. Bollob\'as and A. D. Scott, Judicious partitions of graphs, Period. Math. Hungar. \textbf{26} (1993), 125--137.
\bibitem{BS99}
B. Bollob\'as and A. D. Scott, Exact bounds for judicious partitions of graphs, Combinatorica \textbf{19} (1999), 473--486.
\bibitem{BScut}
B. Bollob\'as and A. D. Scott, Better bounds for Max Cut, in \emph{Contemporary Combinatorics}, Bolyai Soc. Math. Stud. \textbf{10}, J\'anos Bolyai Math. Soc., Budapest, 2002, 185--246.
\bibitem{BS02}
B. Bollob\'as and A. D. Scott, Problems and results on judicious partitions, Random Structures Algorithms \textbf{21} (2002), 414--430.
\bibitem{BS10}
B. Bollob\'as and A. Scott, Max $k$-cut and judicious $k$-partitions, Discrete Math. \textbf{310} (2010), 2126--2139.
\bibitem{Edwards}
C. S. Edwards, Some extremal properties of bipartite subgraphs, Canad. J. Math. \textbf{25} (1973), 475--485.
\bibitem{Edwards75}
C. S. Edwards, An improved lower bound for the number of edges in a largest bipartite subgraph, in \emph{Proceedings of the Second Czechoslovak Symposium on Graph Theory}, Prague, 1975, 167--181.
\bibitem{FHZ}
G. Fan, J. Hou, and Q. Zeng, A bound for judicious $k$-partitions of graphs, Discrete Appl. Math. \textbf{179} (2014), 86--99.
\bibitem{KW}
P. Kuang and Y. Wang, Tight bounds for judicious 3-partitions of graphs, \mbox{arXiv:2509.20994v2} (2025).
\bibitem{LXnote}
M. Liu and B. Xu, A note on $k$-partitions of graphs, Acta Math. Sinica (Chin. Ser.) \textbf{59} (2016), 247--252.
\bibitem{LX}
M. Liu and B. Xu, On judicious partitions of graphs, J. Comb. Optim. \textbf{31} (2016), 1383--1398.
\bibitem{MB}
D. W. Matula and L. L. Beck, Smallest-last ordering and clustering and graph coloring algorithms, J. ACM \textbf{30} (1983), 417--427.
\bibitem{Scott}
A. Scott, Judicious partitions and related problems, in \emph{Surveys in Combinatorics 2005}, London Math. Soc. Lecture Note Ser. \textbf{327}, Cambridge Univ. Press, Cambridge, 2005, 95--118.
\bibitem{WH}
S. Wu and J. Hou, Graph partitioning: an updated survey, AKCE Int. J. Graphs Comb. \textbf{20} (2023), 9--19.
\bibitem{XY09}
B. Xu and X. Yu, Judicious $k$-partitions of graphs, J. Combin. Theory Ser. B \textbf{99} (2009), 324--337.
\bibitem{XY11}
B. Xu and X. Yu, Better bounds for $k$-partitions of graphs, Combin. Probab. Comput. \textbf{20} (2011), 631--640.
\end{thebibliography}
\end{document}